\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=30mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{17,69,110}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
  pdftitle={Uniformly distributed power sequences from quadratic Pisot Cantor sets},pdfauthor={Jiale He}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\calI}{\mathcal I}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\wt}{\widetilde}
\newcommand{\norm}[2]{\lVert #1\rVert_{#2}}
\begin{document}
\begin{center}
{\LARGE\bfseries Uniformly distributed power sequences\\from quadratic Pisot Cantor sets\par}
\medskip
{\large Jiale He\par}
\smallskip
{\small College of Computer Science and Technology\\
Zhejiang University of Technology, Hangzhou, China\\
\url{https://orcid.org/0009-0005-5151-8621}\par}
\end{center}
\begin{abstract}
Let $a,b$ be positive integers with $a^2-2b^2=1$, and let $\alpha$ be
the positive root of $X^2-aX-b$. For $\alpha\ge 2^{10200}$ we prove
that the Cantor set with digits $0$ and $\alpha-1$ in base $\alpha$
contains a point $\xi$ for which $(\xi\alpha^n)_{n\ge 1}$ is uniformly
distributed modulo one. In particular, one can take
$a+b\sqrt{2}=(3+2\sqrt{2})^{4096}$.
These quadratic Pisot numbers give counterexamples to the assertion
in Bugeaud's Problem 10.61. We first construct a stationary law whose
Fourier coefficients at the relevant frequencies are small. We then
adjust probabilities of finite words by varying their two end digits.
Choosing the word length separately for each frequency gives uniform
control as the number of frequencies grows, with the base fixed.
\end{abstract}

\section{The question and the result}\label{sec:intro}
For a real number \(\alpha>2\), let
\[
 C(\alpha)=\left\{(\alpha-1)\sum_{\ell\ge1}\varepsilon_\ell
       \alpha^{-\ell}:\ \varepsilon_\ell\in\{0,1\}\right\}.
\]
Starting with \([0,1]\), one obtains this Cantor set by retaining
the two end intervals of relative length \(1/\alpha\) at each step.
A Pisot number is a real algebraic integer greater than one whose
other conjugates lie in the open unit disc.
Mend\`es France~\cite{MF} asked whether, for every Pisot number
\(\alpha>2\), membership of \(\xi\) in \(C(\alpha)\) rules out
uniform distribution of \((\xi\alpha^n)_{n\ge1}\) modulo one.
We use the formulation of Bugeaud~\cite[Problem~10.61, p.~222]{Bugeaud}.

For an integer base the fractional parts remain in \(C(\alpha)\)
and miss its middle gap. For a nonintegral base, taking fractional
parts between multiplications can change the orbit. In the quadratic
case below, the contracting conjugate keeps a record of the past
digits. It supplies the extra variable in the construction.

\begin{theorem}\label{thm:main}
Let \(a,b\) be positive integers satisfying \(a^2-2b^2=1\) and put
\(\alpha=(a+\sqrt{a^2+4b})/2\). For all sufficiently large \(a\),
\(\alpha\) is a quadratic Pisot number and there exists a point
\(\xi\in C(\alpha)\) such that for every \(0\le u\le v\le1\),
\[
 \lim_{N\to\infty}\frac1N
 \#\{1\le t\le N:\ \{\xi\alpha^t\}\in[u,v]\}=v-u .
\]
\end{theorem}

The solutions \(a+b\sqrt2=(3+2\sqrt2)^h\), \(h\ge1\), give unbounded
bases.
In Appendix~\ref{sec:explicit} we show that \(\alpha\ge 2^{10200}\)
suffices and that \(h=4096\) meets this bound.
This specifies the base. The proof selects the digits of the point
by successive existence arguments.
The point may depend on the base, but the same point works for all
intervals. Write \(-q\) for the other root of \(X^2-aX-b\). Then
\[
 \alpha=a+q,\qquad \alpha q=b,\qquad q=1/\sqrt2+O(a^{-1}).
\]
We take \(a\) large enough that \(\alpha\ge100\) and
\(0.70\le q\le0.72\). A monic integer quadratic with a rational root
would have two integer roots. Thus the polynomial is irreducible
and \(\alpha\) is a quadratic Pisot number of norm \(-b\), with \(b>1\).

\paragraph{Related work.}
Stephan~\cite[Theorem A(i) and Corollary 2.10]{Stephan} characterizes
the existence of a uniformly distributed orbit by the existence of
an invariant probability on the two-sided binary shift whose image
under a specified circle map is Lebesgue measure. He attributes an
earlier implication to Bertrand-Mathis~\cite[Theorem VII]{BM}.
In our setting his sufficient condition for nonexistence
\cite[Theorem C(ii)]{Stephan} requires
\((\log_2\alpha-1)(\log_2(\alpha/b)-1)>1\).
Here the second factor is negative, since \(\alpha/b=1/q<2\).

A contemporaneous manuscript credited to OpenAI Codex and
Cinna Davis~\cite{Davis} reports counterexamples for cubic Pisot
numbers with two nonreal conjugates. Both constructions modify
probabilities of finite paths to control Fourier coefficients.
In the quadratic case there is a single real contracting conjugate,
bounded away from the unit circle as the absolute norm grows.
We use a trace congruence modulo \(b\) to identify the frequencies
to correct, and \(a/b=\sqrt2+O(b^{-2})\) to bound the cost of the
correction. We make no priority claim.

\paragraph{Outline.}
Section~\ref{sec:states} reduces the problem to joint laws of a
real state and a word of future digits. The state encodes the past.
In Section~\ref{sec:seed} a correction to the state density reduces
the initial error to order \(\alpha^{-2}\). The interpolation in
Section~\ref{sec:interpolation} assigns a length to each frequency.
In Section~\ref{sec:blocks} we add signed weights on words of these
lengths. Cancellation at each end preserves consistency.
The key estimate in Section~\ref{sec:response} allows independent
changes of order \(\alpha^{-1}\) in weighted Fourier coordinates.
Its constants are uniform over finite sets of frequencies.
Section~\ref{sec:orbit} uses finite mixtures and concatenation to
obtain one infinite sequence of digits.
Unless indicated otherwise, the constants in \(\ll\) and \(O(\cdot)\)
are uniform for large \(a\), in the frequency set and in the word length.

\section{Consistent laws and the frequency reduction}\label{sec:states}
Put \(r=\alpha^{-1}\), \(d=1+q\), \(c=d/2\), \(s=d/q\) and
\(\ee(z)=\exp(2\pi iz)\). For a bit \(u\) set
\[
 f_u(x)=-qx+d(u-1/2).
\]
For a word \(w=w_1\cdots w_L\), let \(x_0=x\), \(x_h=f_{w_h}(x_{h-1})\)
and \(T_L(w)=(1-r)\sum_{h=1}^L r^{h-1}w_h\), with \(T_0=0\).
For an infinite digit sequence giving \(\xi\in C(\alpha)\), pad the
sequence on the left by zeros. The numbers
\(U_j=\alpha^j+(-q)^j\) are integers by their second-order recurrence.
Since \((\alpha-1)\alpha^j=U_{j+1}-U_j+d(-q)^j\), we get
\begin{equation}\label{eq:trace}
 \xi\alpha^t\equiv \tfrac12+Y_t+
 (1-r)\sum_{h\ge1} r^{h-1}\varepsilon_{t+h}\pmod1,\qquad
 Y_t=d\sum_{h\ge0}(-q)^h\varepsilon_{t-h}-\tfrac12 .
\end{equation}
In particular \(Y_{t+1}=f_{\varepsilon_{t+1}}(Y_t)\).

We work with probability measures \(\Pi_L\) on
\(\R\times\{0,1\}^L\) for all \(L\ge0\). We call the family
\emph{consistent} if both deleting the final digit and sending
\((x,w)\) to \((f_{w_1}(x),w_2\cdots w_L)\) give \(\Pi_{L-1}\)
whenever \(L\ge1\). We require the initial coordinate to lie in
\([-3,3]\). Write
\[
 \Phi_L(\lambda,\mu)=\int \ee(\lambda x+\mu T_L(w))\dd\Pi_L(x,w).
\]
If \(\lambda s+\mu(1-r)\in\Z\), substitution of \(x=(d(w_1-1/2)-x_1)/q\)
and left deletion give
\begin{equation}\label{eq:delete}
 \Phi_L(\lambda,\mu)=\ee(-\lambda s/2)
        \Phi_{L-1}(-\lambda/q,r\mu).
\end{equation}

Define
\begin{align*}
 \calI&=\{(j,k):j\in\Z_{\ge0},\ k\in\Z,\ b\nmid k\},&
 \bar i&=(j,-k)\quad\text{for }i=(j,k),\\
 \lambda_i&=(-\alpha)^j k,&
 \mu_i&=q^j k,\qquad m_i=|\lambda_i|.
\end{align*}
Here \(k\ne0\) and \(m_i^{-1}\le|\mu_i|\le m_i\) since
\(m_i|\mu_i|=b^j k^2\). Distinct indices have distinct \(\lambda_i\)
since no positive power of \(\alpha\) equals its conjugate.
Write \(\Phi_{L,i}=\Phi_L(\lambda_i,\mu_i)\).

\begin{lemma}\label{lem:arithmetic}
For \(i=(j,k)\in\calI\) and \(h=b^j k\) we have
\[
 |\Phi_{L+j}(h,h)|=|\Phi_{L,i}|.
\]
The coefficient \(\theta_i=\lambda_i s+\mu_i(1-r)\) satisfies
\begin{equation}\label{eq:chord}
 |1-\ee(\theta_i)|\gg m_i^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
Put \(R_j=(-\alpha)^j+q^j\). Then \(R_0=2,\ R_1=-a\) and
\(R_{j+2}=-aR_{j+1}+bR_j\). After \(p\le j\) steps the frequency
pair is \(b^{j-p}k((-\alpha)^p,q^p)\), and the coefficient of the
next bit is \(b^{j-p}k(R_p-R_{p+1}/b)\). It is integral for \(p<j\).
This proves the first assertion by \eqref{eq:delete}. At \(p=j\)
it is nonintegral because \(R_{j+1}\equiv(-a)^{j+1}\pmod b\) and
\(\gcd(a,b)=1\). The resulting chord is at least \(4/b\), which
suffices for \(j\ge1\) and for \(|k|\ge c_0 b\), where \(c_0>0\)
is a fixed small constant. In the remaining case
\(\theta_i=(2+a/b)k\). Taking the difference of the squares of
\(\sqrt2 k\) and its nearest integer gives
\(\operatorname{dist}(\sqrt2 k,\Z)\gg |k|^{-1}\).
The error \(O(|k|/b^2)\) is absorbed by decreasing \(c_0\).
\end{proof}

Our goal is thus to make \(\Phi_{L,i}\) small simultaneously for any
finite \(E\subset\calI\) closed under \(i\mapsto\bar i\). We only
need \(L\) sufficiently large in terms of \(E\). The base will have
been fixed before \(E\) is specified.
\section{A law with a second-order error}\label{sec:seed}

\subsection{Derivative estimates}
For a smooth complex function on an interval \(J\), put
\[
 \norm{F}{H,J}=\sum_{\ell\ge0}
   \frac{\sup_J |F^{(\ell)}|}{H^\ell(\ell!)^2}.
\]
Omit \(J\) for the real line or for a periodic function. Leibniz's
formula gives submultiplicativity. Affine substitution with slope of
modulus \(u>0\) changes the scale \(H\) to \(uH\). Increasing \(H\)
reduces the norm and each fixed number of derivatives costs a factor
depending on its order and \(H\) at scale \(2H\). Indeed
\(2^{-\ell}((\ell+j)!/\ell!)^2\) is bounded for fixed \(j\).
In particular
\begin{equation}\label{eq:translation}
 \norm{F(\cdot-z)-F}{2H}\ll_H |z|\norm F H .
\end{equation}
If \(|F|\ge\eta>0\) on \(J\) and \(\norm F{H,J}\le M\), increase the
scale to \(S\ge H\) with \(MH/S\le\eta/2\). The positive-order part
of the norm at scale \(S\) is then at most \(\eta/2\). Applying
Leibniz's formula to \(F(1/F)=1\) up to any finite order and moving
these terms to the left gives \(\norm{1/F}{S,J}\le2/\eta\).

Compactly supported even probability densities of finite norm at some
scale can be chosen on any interval \([-h,h]\), positive inside and
decreasing on \([0,h]\). For example multiply the two translates
\(\psi_0(h+x)\psi_0(h-x)\) and normalize, where
\(\psi_0(x)=\exp(-1/x)\) for \(x>0\) and is zero otherwise.
Cauchy's estimate on the disc of radius \(x/2\) bounds its derivatives
by \(\ell!(2/x)^\ell\exp(-c_1/x)\le C^{\ell+1}(\ell!)^2\).

Use \(\widehat F(z)=\int F(y)\ee(-zy)\dd y\). For functions with
support in an interval of length \(D\), or on the circle with \(D=1\)
and \(z\in\Z\), and \(0<\rho<1\),
\begin{equation}\label{eq:gevrey}
 \begin{split}
 |\widehat F(z)|&\le \frac{D}{1-\rho^2}\norm F H
                \exp(-2\rho\sqrt{2\pi |z|/H}),\\
 \norm{\ee(z\,\cdot)}H&\le\exp(2\sqrt{2\pi |z|/H}).
 \end{split}
\end{equation}
Put \(u=2\pi |z|/H\). Integration by parts and summation
give \(|\widehat F(z)|\sum_{\ell\ge0}u^\ell/(\ell!)^2\le D\norm F H\).
Apply Cauchy--Schwarz to the series for \(\exp(\rho\sqrt u)\).
For the second bound use the square of the series for \(\exp(\sqrt u)\).

\subsection{Transitions with a prescribed density}
Let \(P_h v(x)=\sum_{\ell\in\Z}v(x+\ell h)\). For a compactly
supported even density \(v\) satisfying \(P_dv=1/d,\ P_sv=1/s\), set
\[
 t(x)=\mathcal L v(x)=
 \sum_{j\ge0}\{qv(c-qx+jd)-v(x-(j+1)s)\}.
\]
The sum is locally finite. Reflection and the two periodizations give
\(t(x)+t(-x)=qP_dv(c-qx)-P_sv(x)+v(x)=v(x)\).
Also \(t(x)-t(x-s)=qv(c-qx)-v(x-s)\), so
\begin{equation}\label{eq:stationary}
 t(x)+t(s-x)=qv(c-qx).
\end{equation}
When \(t\ge0\), take \(p_1=t/v,\ p_0=1-p_1\) where \(v>0\).
The next state has density
\(q^{-1}(t((c-y)/q)+t((c+y)/q))=v(y)\).
Thus the initial density and the successive digit probabilities
\(p_{w_h}(x_{h-1})\) define a consistent family.

Put \(U_h=h^{-1}\ind_{[-h/2,h/2]}\), \(\gamma=1/25\),
\(B=(1+d+s)/2,\ W=B+\gamma,\ W'=B+\gamma/2\). Take a density
\(\psi\) as above on \([-\gamma,\gamma]\) and let
\[
 v_*=U_1*U_d*U_s*\psi .
\]
This density has all three periodizations \(P_hv_*=1/h\) for
\(h=1,d,s\), is supported on \([-W,W]\) and is positive inside.
It is nonincreasing for \(x\ge0\) since interval averaging preserves
this property for even functions. In our range of \(q\),
\[
 2<(W'-c)/q<(W-c)/q<2.51<W'<W<\min(3,c/(1-q)).
\]
\begin{lemma}\label{lem:transition}
Let \(v=v_*+h\), where \(h\) is real-valued, even, smooth, supported on
\([-W',W']\) and \(P_dh=P_sh=0\).
If \(\|h\|_\infty\) is sufficiently small then \(v,\mathcal L v\ge0\)
and \(p_0,p_1\) extend smoothly to probabilities on \(\R\).
There are uniform \(\delta,\kappa>0\) with \(v\ge\delta\) and
\(p_0,p_1\ge\kappa\) on \([-2,2]\). Suppose \(v,\wt v\) have bounded
norm at a fixed scale and both perturbations satisfy the hypotheses
above. At a sufficiently large fixed scale \(S\) one has
\[
 \norm{p_u(v)}S\ll 1,\qquad
 \norm{p_u(v)-p_u(\wt v)}S\ll\norm{v-\wt v}S\quad (u=0,1).
\]
\end{lemma}
\begin{proof}
For \(y\ge0\), writing \(z=y+js\) in each summand, we have
\begin{align*}
 (\mathcal L v_*)(y)&=\sum_{j\ge0}\{v_*(z)-qv_*(c+qz)\},\\
 (\mathcal L v_*)(-y)&=\sum_{j\ge0}\{qv_*(c+qz)-v_*(z+s)\}.
\end{align*}
The first sum is at least \((1-q)v_*(y)\) by monotonicity and
\(W<c/(1-q)\). The second only needs comparison for
\(z\le W-s\le0.54\). The convolution \(U_1*U_d*U_s\) at \(B-u\)
is \(u^2/(2ds)\) for \(0\le u\le1\), by integrating over a simplex.
Since \(B-c-qz-\gamma>1\) in this range and \(z+s\ge s\),
\[
 v_*(c+qz)\ge1/(2ds),\qquad v_*(z+s)\le0.54^2/(2ds).
\]
Thus the second sum is nonnegative and is strictly positive for
\(0\le y<(W-c)/q\).

Now \((\mathcal L h)(-y)=0\) for \(y>(W'-c)/q\), and reflection
gives \((\mathcal L h)(y)=0\) for \(y>W'\).
On the two remaining compact ranges the strict bounds just proved
are uniform by continuity in \(q\). Only boundedly many terms occur
there. This proves positivity for small perturbations and the stated
lower bounds. The integral of \(v\) is one by periodization.
For \(|x|>2.51\) we can put \(p_1(x)=\ind_{\{x>0\}}\), in agreement
with the quotient wherever defined. On \([-W',W']\) the density has a
uniform positive lower bound. Apply the reciprocal estimate there,
use the bounded number of affine substitutions in \(\mathcal L\),
and subtract the two quotients. The extension adds no positive-order
derivatives, proving the claims.
\end{proof}

\subsection{Correcting the two-digit error}
The next observation allows us to change the periodization modulo one
while keeping both identities needed for \eqref{eq:stationary}.
\begin{lemma}\label{lem:inverse}
For a smooth even real function \(g\) on \(\R/\Z\) of mean zero there
is an even real \(h=\mathcal Rg\) supported on \([-W',W']\) with
\(P_dh=P_sh=0,\ P_1h=g\). At each fixed scale \(H\) one has
\(\norm h S\ll_H\norm g H\) for some fixed \(S\) independent of \(a\).
\end{lemma}
\begin{proof}
For \(k\ge1\), both \(kq\) and \(k/q\) are at distance \(\gg k^{-3}\)
from \(\Z\). Indeed \(q,1/q\) differ from \(1/\sqrt 2,\sqrt2\)
by \(O(a^{-1})\). For \(k\le c_2\sqrt a\) with \(c_2\) small, the
difference-of-squares argument gives a lower bound \(\gg k^{-1}\).
Otherwise \(a\ll k^2\). Taking the algebraic norm with \(m\) the
corresponding nearest integer gives
\[
 |kq-m|\ge(k\alpha+|m|)^{-1},\qquad
 |k-mq|\ge(k+|m|\alpha)^{-1}
\]
respectively, and \(m=O(k)\).

Let \(\Delta_h F(x)=F(x-h/2)-F(x+h/2)\).
Define a mean-zero periodic \(G\) by
\[
 \widehat G(k)=
 \frac{\widehat g(k)}{-4\sin(\pi kd)\sin(\pi ks)}\qquad(k\ne0).
\]
The reciprocal multiplier is \(O(|k|^6)\). Integrating \(g\) by
parts \(\ell+8\) times and summing absolutely gives
\(\|G^{(\ell)}\|_\infty\ll\|g^{(\ell+8)}\|_\infty\) uniformly in
\(\ell\). Thus \(\norm G{2H}\ll_H\norm g H\).
Take \(\chi=U_1*\psi_1\) for an even smooth probability density of
finite norm supported on \([-\gamma/2,\gamma/2]\). Then \(P_1\chi=1\).
The function \(\mathcal Rg=\Delta_d\Delta_s(\chi G)\) has the required
support and norm. Periodization at each difference step cancels the
two translates, and \(P_1\mathcal Rg=\Delta_d\Delta_sG=g\).
\end{proof}

\begin{proposition}\label{prop:seed}
For all sufficiently large \(a\) there is a single density \(v\)
as in Lemma~\ref{lem:transition} with \(\norm v{H_0}\) and
\(\norm{p_u}{H_0}\) bounded uniformly at a fixed \(H_0\).
For its consistent family of single-digit transitions, denoted by
a superscript \(0\), there is a fixed \(\tau_0>0\) such that
\begin{equation}\label{eq:seed}
 |\Phi^0_{L,i}|\ll r^2\exp(-\tau_0\sqrt{m_i})
 \qquad(i\in\calI,\ L\ge2).
\end{equation}
\end{proposition}
\begin{proof}
Let \(F_{v,w}(x)=v(x)\prod_{h=1}^{|w|}p_{w_h}(v)(x_{h-1})\)
and \(D_\ell(w)=\sum_{j=1}^{\ell} r^j(w_{j+1}-w_j)\).
The periodized density of \(x+D_1\) is \(P_1 v+\mathcal E(v)\),
where
\[
 \mathcal E(v)=P_1\sum_{|w|=2}
      \{F_{v,w}(\cdot-D_1(w))-F_{v,w}\}.
\]
It is even by reflection of \(x\) and complementation of the digits.
The error has mean zero. All supports before periodization lie in a
fixed bounded interval. By Lemma~\ref{lem:transition} and
\eqref{eq:translation} its norm at some fixed scale is \(O(r)\)
for \(v=v_*\). Choose
\[
 v=v_*-\mathcal R\mathcal E(v_*).
\]
Lemma~\ref{lem:inverse} gives \(v-v_*=O(r)\) in norm at a fixed larger
scale. Thus Lemma~\ref{lem:transition} applies. Subtracting the products
for the four two-digit words gives a difference \(O(r)\) in norm.
Applying \eqref{eq:translation} to those differences supplies another
factor \(r\). Since \(P_1v_*=1\), we conclude that \(P_1v+\mathcal E(v)-1=
\mathcal E(v)-\mathcal E(v_*)\) has norm \(O(r^2)\).

For an integer \(k\ne0\) the phase from \(T_L\) can be evaluated at
\(T_L-w_1=D_{L-1}-r^Lw_L\). To pass from \(D_1\) to \(D_{L-1}\)
add each displacement in turn. For the \(\ell\)-th displacement the
density increment is the periodization of
\[
 \sum_{|w|=\ell+1}
 \{F_{v,w}(\cdot-D_\ell(w))-F_{v,w}(\cdot-D_{\ell-1}(w))\}.
\]
By the product bound the individual densities have norm at most
\(C^{\ell+2}\) at a common scale, since all state maps have slope of
modulus at most one. Hence the increment costs \(O(C_3^\ell r^\ell)\)
at twice that scale. The final displacement costs \(O(C_3^L r^L)\).
For large \(a\) these errors starting at \(\ell=2\) sum to \(O(r^2)\).
Equation~\eqref{eq:gevrey} proves \eqref{eq:seed} when \(j=0\).

For \(j\ge1\) sum the conditional phases \(\ee(\mu_i T_L)\) with
their single-step probabilities. On increasing the length to \(\ell\)
the increment has norm \(O(C_4^\ell |\mu_i|r^{\ell-1})\), by right
deletion and \(|\ee(z)-1|\le2\pi|z|\). Multiply the sum by \(v\)
and apply \eqref{eq:gevrey} on the line. This gives
\(O((1+m_i)\exp(-c_3\sqrt{m_i}))\) for fixed \(c_3>0\). Since
\(m_i\ge\alpha\), decreasing the rate absorbs both \(1+m_i\) and
\(\alpha^2\). The choices of scale above involved only a fixed
number of increases, independent of \(L\).
\end{proof}
\section{Interpolation and the choice of lengths}\label{sec:interpolation}
Fix a nonempty finite symmetric set \(E\subset\calI\).
Write \(I=[-1/2,1/2]\), \(A=\log\alpha\), \(\zeta_i=\lambda_i/q\).
We separate all the \(\zeta_i\) at once by finite linear combinations
of translates of one smooth density.

\begin{lemma}\label{lem:interpolate}
At every sufficiently large fixed scale \(H\) there are functions
\(J_i(y)=\ee(\zeta_i y)g_i(y)\), \(i\in E\), supported on
\([-51/110,51/110]\), with
\begin{equation}\label{eq:inter}
 \widehat J_i(\zeta_t)=\ind_{\{i=t\}},\qquad
 J_{\bar i}=\overline{J_i},\qquad
 \norm{g_i}H\le G_i=C_5\exp\!\left(\frac{4\log^2(2+m_i)}A\right).
\end{equation}
Here \(C_5\) is independent of \(E\).
\end{lemma}
\begin{proof}
Fix \(i=(j,k)\) and write \(m=m_i\), \(h_\ell=q/\alpha^\ell\),
\(K=\max_{(p,u)\in E}|u|\), \(N=2K+1\).
For each level \(\ell\) present in \(E\) construct a finite
exponential sum \(B_\ell(z)=\sum_v w_v\ee(z t_v)\) with
\(|t_v|\le h_\ell/2\). Its zeros must include
\(z=\zeta_t-\zeta_i\) for \(t\ne i\) in that level.

For level \(j\) use
\[
 B_\ell(z)=\frac1N\sum_{v=-K}^K
   \ee\big((z+\eta)h_\ell v/N\big)
\]
with \(\eta=0\). Use the same formula with \(\eta=\zeta_i\) when
\(\alpha^\ell>8m\). The required zeros follow in either case since
\((z+\eta)h_\ell\) is a nonzero integer of absolute value at most
\(2K\). The sum of absolute weights is one and \(B_j(0)=1\).
For \(\alpha^\ell>8m\), the bound
\(|B_\ell(0)-1|\le\pi m/(2\alpha^\ell)\) follows from
\(4K(K+1)<N^2\). The sum of these errors is at most
\(\pi/(16(1-r))<1/2\), so the product of these factors at zero
has modulus greater than \(1/2\).

For each remaining \(\ell\ne j\) take
\[
 B_\ell(z)=\ee(-zh_\ell/2)\big(1-\ee((z+\zeta_i)h_\ell)\big).
\]
This has the required zeros and costs two in absolute weights.
We claim that \(|B_\ell(0)|\ge m^{-2}\).
Write \(D=\alpha^\ell\) and take a nearest integer \(u\) to
\(\lambda_i/D\). If \(u=0\), then \(2m\le D\le8m\), so
\(D\ge100\) and \(m\ge100/8\). The chord has length at least \(1/2\).
Otherwise \(D\le2m\) and \(|u|D\le2m\).
The algebraic integer \(X=\lambda_i-uD\) is nonzero, since equality
would make \(\alpha^{|j-\ell|}\) rational. Its conjugate
\(X'=\mu_i-u(-q)^\ell\) satisfies \(D|X'|\le2m^2+2m\le4m^2\).
Thus \(|XX'|\ge1\) gives \(|\lambda_i/D-u|\ge1/(4m^2)\),
as desired by the elementary chord bound.

Write \(\prod_\ell B_\ell(z)=\sum_v w_v\ee(z t_v)\) using new
weights and shifts, and \(M=\sum_v w_v\ne0\).
There are at most \(\log(8m)/A\) levels of the last kind, since
level \(j\) is excluded. Consequently
\[
 |t_v|\le\frac{q}{2(1-r)}\le\frac4{11},\qquad
 \frac{\sum_v|w_v|}{|M|}\le 2(2m^2)^{\log(8m)/A}
       \le 2\exp(4\log^2(2+m)/A).
\]
The last estimate uses the arithmetic--geometric mean inequality for
\(\log(2m^2)\) and \(\log(8m)\), followed by \(4m^{3/2}\le(m+2)^2\).
Indeed, for \(m>0\) the ratio \((m+2)^2/(4m^{3/2})\) has its minimum
\(\smash{8/(3\sqrt6)}>1\) at \(m=6\).
Take \(g_i(y)=M^{-1}\sum_v w_v\varphi(y+t_v)\), where \(\varphi\)
is a smooth real probability density of finite norm supported on
\([-1/10,1/10]\). Its transform is \(\widehat\varphi(z)\prod B_\ell(z)/M\).
Negating \(k\) conjugates the weights. This proves the lemma with
\(C_5=2\norm\varphi H\).
\end{proof}

\subsection{Weights and lengths}
Choose \(\tau>0\) with \(\tau\le\tau_0\) once and for all, sufficiently
small that \(H=7\pi/\tau^2\) accommodates the norms in
Proposition~\ref{prop:seed}, \(1/v\) on \([-2,2]\) and
Lemma~\ref{lem:interpolate}. Set
\[
 H_T=\frac{19\pi}{2\tau^2},\qquad H_+=\frac{13\pi}{\tau^2},\qquad
 qH_+\le H_T,\quad qH_T\le H.
\]
Define
\begin{equation}\label{eq:length}
 s_i=\frac{\tau\sqrt{m_i}}{128},\qquad
 W_i=\exp(128s_i),\qquad n_i=1+\lfloor s_i/A\rfloor .
\end{equation}
By \eqref{eq:gevrey}, \(\norm{J_i}{H_+}\le G_i\exp(124s_i)\).
Two useful estimates uniform in \(E\) are
\begin{equation}\label{eq:cost}
 \sum_{i\in E}m_i^{-2}\le8,\qquad
 m_i^5 G_i\le U\exp(\sqrt{s_i}/4).
\end{equation}
Indeed, sum \(2\sum_{k\ge1} k^{-2}\) over levels with weights
\(\alpha^{-2j}\). The second bound follows with fixed \(U\) because
\(A\ge4\) and \(\sqrt{s_i}\) grows as a positive multiple of
\(m_i^{1/4}\). Finally
\begin{equation}\label{eq:scale}
 \alpha^{n_i}\le\alpha\exp(s_i),\qquad
 |\mu_i| r^{n_i}\le m_i\sqrt r\exp(-s_i/2)\le1/4
\end{equation}
for all sufficiently large \(a\). For the latter use
\(A n_i\ge\max(A,s_i)\) and boundedness of
\(m_i\exp(-s_i/2)\). The frequency-dependent length gives both a
small last-digit phase and, later, a small variation of its tail.
\section{Signed blocks and positive probabilities}\label{sec:blocks}
For each \(n\ge1\) take a real smooth function \(h_n\) supported in
\(\operatorname{int} I\), only finitely many of them nonzero. Put
\(C_0=2/\kappa\), taking \(\kappa\le1\), and require
\begin{equation}\label{eq:small}
 \sum_{n\ge1} C_0^n\norm{h_n}{H_+}\le\kappa\delta/2 .
\end{equation}
At a state \(x\) a single digit \(u\) has weight \(p_u(x)\).
The only longer blocks allowed have a first bit \(u\), a string of
\(n-1\) ones and a final bit \(w\). They have weight
\begin{equation}\label{eq:block}
 Q_n(x;u1^{n-1}w)=(-1)^{u+w}\frac q{v(x)}h_n(f_u(x)).
\end{equation}
Take this to be zero off the inverse image of \(I\).
On that inverse image \(|x|\le(c+1/2)/q<2\), so the quotient is
well defined. For a word \(w\) let \(F(x;w)\) be the sum over all
partitions of \(w\) into such consecutive blocks of the product of
their weights. Use the state immediately before each block in its
weight, updating the state one digit at a time throughout. The empty
word has weight one.

\begin{lemma}\label{lem:positive}
For every \(x\) the quantities \(F(x;w)\) at length \(L\) are
probabilities. The joint densities
\(\dd\Pi_L(x,w)=v(x)F(x;w)\dd x\) form a consistent family.
Moreover the conditional sums
\[
 B_D(x;\nu)=\sum_{|w|=D} F(x;w)\ee(\nu T_D(w))
\]
satisfy
\begin{equation}\label{eq:tail}
 \norm{B_D(\cdot;\nu)-1}{H_T}\ll |\nu|
\end{equation}
for all \(D\ge0,\ \nu\in\R\).
\end{lemma}
\begin{proof}
Summing over the final digit gives right deletion. A last singleton
uses \(p_0+p_1=1\) and the two endings of a longer block cancel.
For left deletion, a first singleton uses \eqref{eq:stationary}.
In the other case change variables to \(y=f_u(x)\). The Jacobian
and initial density cancel the factor \(q/v(x)\) in \eqref{eq:block}.
Both preimages are available on \(I\) and everything following the
first digit depends only on \(y\) and the remaining digits. The two
first-bit signs therefore cancel. The support bound on \(v\) gives
the required initial range.

For positivity, every single-digit probability along a nonzero long
block is at least \(\kappa\). This holds for the first bit by the
inverse-image bound, and for the rest since \(f_1\) preserves
\([-1/2,5/4]\supset I\). If any single-digit probability along a word
vanishes then every partition has weight zero. Otherwise divide the
partition sum for each prefix of length \(\ell\) by the product of
its single-digit probabilities and call the quotient \(Z_\ell\).
Grouping by the last block gives \(Z_0=1\) and
\[
 Z_\ell=Z_{\ell-1}+
 \sum_{1\le n<\ell}\omega_{n,\ell}Z_{\ell-n-1},\qquad
 |\omega_{n,\ell}|\le\delta^{-1}\kappa^{-n-1}\|h_n\|_\infty .
\]
Assuming \(Z_j\ge Z_{j-1}/2\) up to \(\ell-1\), the error is bounded
by \(Z_{\ell-1}\sum_n 2^n|\omega_{n,\ell}|\le Z_{\ell-1}/2\)
by \eqref{eq:small}. This proves the induction. Right deletion now
gives total mass one for each starting state.

For \eqref{eq:tail}, the norm of any block weight at scale \(H_T\)
is bounded by a fixed constant. Indeed \(qH_+\le H_T\) and the
quotient is only used on the indicated inverse image, with a smooth
zero extension. Each state map contracts and the number of partitions
at length \(\ell\) is at most \(2^\ell\). Thus
\(\norm{F(\cdot;w)}{H_T}\le C^\ell\). By right deletion the difference
\(B_\ell-B_{\ell-1}\) costs at most
\(2\pi|\nu|r^{\ell-1}(2C)^\ell\). Sum from \(\ell=1\), using
\(B_0=1\) and increasing the lower bound on \(a\) if necessary.
\end{proof}
\section{Changing the Fourier coefficients}\label{sec:response}
For a vector \(z=(z_i)_{i\in E}\) put
\(\|z\|_W=\max_{i\in E}W_i|z_i|\), and call it symmetric if
\(z_{\bar i}=\overline{z_i}\). Write \(\Phi_L(h)\) for the vector of
coefficients of the law with blocks \(h=(h_n)_{n\ge1}\).
\begin{proposition}\label{prop:response}
There are absolute constants \(\beta>0,\ C<\infty\) such that for all
sufficiently large \(a\), all finite symmetric nonempty \(E\), all
\(L\ge1+\max_{i\in E} n_i\), and every symmetric target \(z\) with
\(\|z\|_W\le R=\beta r\), one can choose \(h\) satisfying
\eqref{eq:small} with
\begin{equation}\label{eq:response}
 \|\Phi_L(h)-\Phi_L^0-z\|_W\le C r^{15/16}R .
\end{equation}
\end{proposition}

\subsection{An exact expansion}
Fix the observed index \(t\in E\) and write \(\lambda=\lambda_t\),
\(\mu=\mu_t\). Group the partitions containing a long block by its
first occurrence, as in Figure~\ref{fig:blocks}. Let \(u\) be the
prefix of \(p\) singletons, and \(b_1,b_2\) the two ends of that block.
Let \(y=f_{b_1}(x_p)\). Working backwards gives affine functions of
\(y\), starting from
\[
 x_p=(d(b_1-1/2)-y)/q,\qquad
 x_{j-1}=(d(u_j-1/2)-x_j)/q\quad(1\le j\le p).
\]
Let \(z_b^*(y)=f_b(f_1^{\,n-1}(y))\), using the \((n-1)\)-fold
iterate of \(f_1\), and \(D=L-p-n-1\).
Define
\begin{align*}
 P_{p,u,b_1}(y)&=q^{-p}\frac{v(x_0)}{v(x_p)}
      \prod_{j=1}^p p_{u_j}(x_{j-1}),\\
 V_{p,n}(y)&=\sum_{b=0,1}(-1)^b
   \ee(\mu(1-r)r^{p+n}b)\,B_D(z_b^*(y);\mu r^{p+n+1}),\\
 M_{p,n,u,b_1}&=T_p(u)+(1-r)
       \left(r^p b_1+\sum_{j=p+1}^{p+n-1}r^j\right).
\end{align*}
The first expression is used only on \(I\), where \(|x_p|\le2\).
Then \(\Phi_{L,t}(h)-\Phi_{L,t}^0\) equals
\begin{equation}\label{eq:expand}
 \sum_{\substack{p+n+1\le L\\ |u|=p,\ b_1=0,1}}
 (-1)^{b_1}\ee(\lambda x_0(0)+\mu M_{p,n,u,b_1})
 \int_I h_n(y)P_{p,u,b_1}(y)V_{p,n}(y)
         \ee(\lambda(-q)^{-p-1}y)\dd y ,
\end{equation}
with \(p\ge0,\ n\ge1\). Indeed the Jacobian \(q^{-p-1}\) and the
factor \(q/v(x_p)\) give the displayed prefix weight. Summing over
partitions of the remaining word and over the last bit gives
\(V_{p,n}\). The partition into singletons alone supplied
\(\Phi_{L,t}^0\).
\begin{figure}[tb]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(142,32)
\small
\put(3,10){\framebox(35,10){\(u_1\ \cdots\ u_p\)}}
\put(38,10){\framebox(13,10){\(b_1\)}}
\put(51,10){\framebox(39,10){\(1\ \cdots\ 1\)}}
\put(90,10){\framebox(13,10){\(b_2\)}}
\put(103,10){\framebox(36,10){\(w_1\ \cdots\ w_D\)}}
\put(38,22){\line(0,1){1.5}}
\put(38,23.5){\line(1,0){65}}
\put(103,22){\line(0,1){1.5}}
\put(38,25){\makebox(65,5){first long block, \(n+1\) digits}}
\put(3,22){\makebox(35,5){single digits}}
\put(103,22){\makebox(36,5){all partitions}}
\put(3,8){\line(0,1){2}}
\put(38,8){\line(0,1){2}}
\put(51,8){\line(0,1){2}}
\put(103,8){\line(0,1){2}}
\put(3,4){\makebox(0,0){\(x_0\)}}
\put(38,4){\makebox(0,0){\(x_p\)}}
\put(51,4){\makebox(0,0){\(y\)}}
\put(103,4){\makebox(0,0){\(z_{b_2}^*(y)\)}}
\end{picture}
\caption{Grouping by the first long block. The states are shown
at the cuts. Integration in \(y\) exposes the prefix frequency
\(\lambda_t(-q)^{-p-1}\). The middle string may be empty.
The diagram was typeset from the block definitions with OpenAI Codex.}
\label{fig:blocks}
\end{figure}

When \(p=0\), \(P_{0,u,b_1}=1\). Summing over \(b_1\) gives
\begin{equation}\label{eq:first}
 \sum_{n<L} A_{t,n}\int_I h_n(y)\ee(-\zeta_t y)V_{0,n}(y)\dd y,
\end{equation}
where the first and last digits give the respective factors in
\begin{align*}
 A_{t,n}
 &=\ee\left(-\lambda s/2+\mu(1-r)\sum_{j=1}^{n-1}r^j\right)
       (1-\ee(\theta_t)),\\
 D_{t,n}&=A_{t,n}\big(1-\ee(\mu(1-r)r^n)\big).
\end{align*}
By \eqref{eq:tail} and the small-phase chord bound in
\eqref{eq:scale}, for \(n=n_t\) we have
\begin{equation}\label{eq:diagonal}
 |D_{t,n}|^{-1}\ll m_t^2\alpha^n,\qquad
 \left|\frac{A_{t,n}V_{0,n}(0)}{D_{t,n}}-1\right|\ll r .
\end{equation}
Indeed the last chord is at least \(4|\mu|(1-r)r^n\), the first is
bounded below by \eqref{eq:chord}, and the tail error before multiplying
by \(A_{t,n}\) is \(O(|\mu|r^{n+1})\).

\subsection{Choice of the blocks}
Set
\begin{equation}\label{eq:choose}
 h_n(y)=\sum_{\substack{i\in E\\n_i=n}}
                \frac{z_i}{D_{i,n}}J_i(y).
\end{equation}
The terms are paired by conjugation, so these functions are real.
Take \(a\) large enough that \(A\ge\log C_0\). Then
\(C_0^{n_i}\alpha^{n_i}\le C_0\alpha\exp(2s_i)\).
Equations~\eqref{eq:length}--\eqref{eq:cost} and
\eqref{eq:diagonal} therefore give
\[
 \sum_n C_0^n\norm{h_n}{H_+}
 \ll \alpha R \sum_{i\in E}m_i^2 G_i \exp(-2s_i)
 \ll \beta .
\]
Choose \(\beta>0\) small enough for \eqref{eq:small}. This calculation
uses the bound for \(D_{i,n_i}\) alone, which is independent of the
perturbed laws. Hence the use of \eqref{eq:tail} in the second part of
\eqref{eq:diagonal} is justified for the functions just chosen.

In \eqref{eq:first}, replace \(V_{0,n}(y)\) by \(V_{0,n}(0)\).
By \eqref{eq:inter} this part is exactly
\(z_t A_{t,n_t} V_{0,n_t}(0)/D_{t,n_t}\). All the assigned lengths
are present by the assumption on \(L\). Thus the weighted error from
this part is \(O(rR)\). We now bound the discarded variation and the
terms with nonempty prefixes.

\subsection{Control of the remaining integrals}
Let \(S_p=Hq^{-p-1}\). On \(I\), the affine substitutions in
\(P_{p,u,b_1}\) have slopes of modulus at most \(q^{-p-1}\). Therefore
\(\norm{P_{p,u,b_1}}{S_p,I}\le C_6^{p+1}\).
The slope of \(z_b^*\) has modulus \(q^n\). Since \(qH_T\le H\), the
tail terms \(B_D(z_b^*(\cdot);\mu r^{p+n+1})-1\) have norm
\(O(|\mu|r^{p+n+1})\) at scale \(Hq^{n-1}\). Thus
\begin{align}
 \norm{V_{p,n}}{S_p,I}&\ll m_t r^{p+n},\label{eq:vbound}\\
 \norm{V_{0,n}-V_{0,n}(0)}{S_0,I}&\ll q^{n-1}m_t r^{n+1}.
 \label{eq:center}
\end{align}
For \eqref{eq:vbound} take the difference of the two final phases
after replacing both tails by one. For \eqref{eq:center} that
constant cancels. Each positive-order term gains at least the ratio
\(Hq^{n-1}/S_0\) on increasing the scale. The zeroth order difference
is bounded by the first derivative on \(I\), costing at most a fixed
factor times \(q^{n-1}\).

After substituting \eqref{eq:choose}, the oscillation in the term
from \(i\) has frequency
\[
 \omega=\lambda_i/q+\lambda_t(-q)^{-p-1},\qquad
 |\omega|/S_p=\Delta/H,\qquad
 \Delta=|\lambda_t-(-q)^p\lambda_i|.
\]
Apply \eqref{eq:gevrey} at scale \(S_p\) with \(\rho=63/64\) to
the product of \(g_i\) and the remaining factors on \(I\), extended
by zero. This is smooth since \(g_i\) is supported strictly inside
\(I\). As \(2\rho\sqrt{2/7}>33/32\), we obtain decay
\(\exp(-(33/32)\tau\sqrt\Delta)\).
Using \eqref{eq:diagonal} to cancel \(r^{n_i}\), a single error
term in \eqref{eq:expand}, including the target coefficient and
the weight \(W_t\), is bounded by
\begin{equation}\label{eq:raw}
 C_7^{p+1} R\,m_i^2 G_i\,r^{\max(1,p)}
  \frac{W_t}{W_i}m_t\exp(-(33/32)\tau\sqrt\Delta)\,b_{p,i},
 \qquad
 b_{p,i}=\begin{cases}q^{n_i-1}&p=0,\\1&p>0.\end{cases}
\end{equation}

To estimate the last factors use \(m_t\le q^p m_i+\Delta\). Then
\[
 \frac{W_t}{W_i} m_t\exp(-(33/32)\tau\sqrt\Delta)
 \le (m_i+\Delta)\exp(-\tau\sqrt\Delta/32)
       \exp(-(1-q^{p/2})\tau\sqrt{m_i}).
\]
The first product on the right is \(O(m_i)\).
When \(p\ge1\), the last exponential is at most \(\exp(-16s_i)\)
because \(\sqrt q<7/8\). When \(p=0\), the prefactor
\(q^{n_i-1}\) is at most \(q^{-1}\exp(-s_i/(4A))\), since
\(-\log q>1/4\). In either case the last factors of \eqref{eq:raw},
starting with \(W_t/W_i\), are \(O(m_i\exp(-s_i/(4A)))\).
This second source of decay also covers exact coincidence
\(\Delta=0\).

By \eqref{eq:cost} and completion of the square,
\[
 m_i^3G_i\exp(-s_i/(4A))
 \le U m_i^{-2}\exp(\sqrt{s_i}/4-s_i/(4A))
 \le U m_i^{-2}\exp(A/16).
\]
There are at most \(2^{p+1}\) choices of prefix and first bit, and
only one length \(n_i\) for a given \(i\).
Summing \eqref{eq:raw} first in \(i\) and then in \(p\) now costs
\[
 O\left(Rr^{-1/16}\left(r+\sum_{p\ge1}(2C_7r)^p\right)\right)
   =O(Rr^{15/16}).
\]
Together with the constant part of \eqref{eq:first} this proves
Proposition~\ref{prop:response}. All increases of the lower bound
on \(a\) have been independent of \(E,L,z\).
\section{From finite mixtures to one infinite word}\label{sec:orbit}

\begin{lemma}\label{lem:mix}
Fix any sufficiently large base as in Theorem~\ref{thm:main}.
Given \(E,L\) as in Proposition~\ref{prop:response} and any
\(\epsilon>0\), there is a consistent family with
\(\max_{i\in E}|\Phi_{L,i}|\le\epsilon\).
\end{lemma}
\begin{proof}
Fix the lower bound on \(a\) one last time so that
\(\|\Phi_L^0\|_W\le R/8\) and the right side of
\eqref{eq:response} is at most \(R/8\). This is possible by
\eqref{eq:seed} and \(R=\beta r\).
Take one coordinate from each conjugate pair. At each such coordinate
give \(W_i z_i\) one of the four values \(R,-R,\mathrm iR,-\mathrm iR\)
and use conjugation at the other coordinate. For every vertex so
obtained we have a consistent family whose coefficient vector is
within \(R/4\) of that vertex in weighted norm.
The convex hull of these vertices contains the symmetric ball of
radius \(R/2\), since each planar diamond contains the corresponding
disc and we may multiply the coordinate mixing weights.

Start with the initial family. If the current coefficient vector
is \(X\ne0\), put \(u=\|X\|_W\). By mixing the vertex families
we obtain a vector \(Y\) within \(R/4\) of \(-RX/(2u)\). Mixing this
family into the current one with weight \(2u/(R+2u)\) gives a vector
of norm at most \(u/2\). At every step the same mixing weights are
used for all lengths, preserving both deletions. Finitely many steps
suffice.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Keep the base fixed. For each \(N\ge1\) factor the integers
\(1\le |h|\le N\) as \(h=b^{j(h)}k\), \(b\nmid k\), and let \(E\)
be the resulting set of pairs \((j(h),k)\). Let \(J=\max j(h)\).
Choose \(L\) as in Lemma~\ref{lem:mix} with \(Nr^L\le1/N\), and
use that lemma with \(\epsilon=1/N\). Lemma~\ref{lem:arithmetic}
gives
\[
 |\Phi_{L+j(h)}(h,h)|\le 1/N,\qquad 1\le |h|\le N.
\]
Choose \(P\ge1\) with \(Nq^P\le1/N\) and a length \(Q\) so large
that \((P+L+J+1)/Q\le1/N\). Take the word marginal \(\pi\) of
\(\Pi_Q\). For each \(P\le t\le Q-L-J\), deletion at both ends
shows that
\[
 \left|\int\ee\big(h(x_t+1/2+
      T_{L+j(h)}(w_{t+1}\cdots w_{t+L+j(h)}))\big)
          \dd\Pi_Q(x,w)\right|\le1/N.
\]

Place \(w\) anywhere in an infinite digit sequence.
By \eqref{eq:trace} the actual exponential at its \(t\)-th position
differs from the integrand by \(O(N(q^P+r^L))=O(1/N)\).
Indeed the outside past gives a uniformly bounded initial state
whose effect contracts by \(q^t\), and the unobserved future costs
at most \(r^L\). This estimate holds for every compatible initial
state and every surrounding sequence. It therefore holds after
averaging the integrand over the conditional initial state for any
word of positive probability.

Approximate \(\pi\) by a rational probability vector on its support
with sum of absolute errors at most \(1/N\). Concatenate the words
in any order with multiplicities given by a common denominator.
Call the resulting word \(W^{(N)}\). The preceding comparison, the
approximation error, and the at most \(1/N\) fraction of boundary
positions show that every occurrence of \(W^{(N)}\), in any context,
has exponential averages \(O(1/N)\) for \(1\le|h|\le N\).

Choose all these words first. Form one infinite sequence by repeating
\(W^{(N)}\) a positive finite number of times in stage \(N\), so that
the total length through this stage is at least
\((N+1)^2(|W^{(N+1)}|+1)\). Along arbitrary prefixes the proportion
of the last incomplete copy tends to zero. Every fixed collection of
initial stages also has vanishing proportion. Thus for each fixed
\(h\ne0\) the exponential average along the orbit tends to zero.
This is the sufficient direction of Weyl's criterion~\cite{Weyl}.
For completeness, the averages of any trigonometric polynomial
now tend to its integral on the circle. The same holds for continuous
functions by uniform approximation. Indeed, convolution with
\[
 K_M(x)=M^{-1}\left|\sum_{j=0}^{M-1}\ee(jx)\right|^2
\]
gives trigonometric polynomials converging uniformly to the function.
The kernels have mass one by orthogonality and tend uniformly to zero
off any fixed neighbourhood of zero by the geometric sum formula.
Uniform continuity gives the assertion. Squeezing the indicator of
an arc between continuous functions with linear ramps of arbitrarily
small width gives the interval limits. Singletons have frequency
zero by the same upper bound. Thus identification of the endpoints
\(0,1\) on the circle does not change any of the required limits.
\end{proof}
\appendix
\section{An explicit sufficient bound}\label{sec:explicit}

\begin{proposition}\label{prop:explicit}
For positive integers \(a,b\) with \(a^2-2b^2=1\), the conclusion of
Theorem~\ref{thm:main} holds whenever \(\alpha\ge 2^{10200}\).
In particular it holds for \(a+b\sqrt2=(3+2\sqrt2)^{4096}\).
\end{proposition}

We give direct numerical bounds for the proof above. They use the
exact periodic inverse in Lemma~\ref{lem:inverse}. We distinguish
the independent formal computation in Appendix~\ref{sec:formal}.
Throughout this appendix take
\[
 \tau=2^{-432},\qquad \beta=2^{-5800},\qquad
 U=2^{5560},\qquad \delta=\kappa=2^{-60},\qquad
 H=7\pi/\tau^2 .
\]
Suppose \(\alpha\ge 2^{10200}\). Since \(q=b/\alpha<b/a<1\),
we have \(a\ge100\). The Pell equation gives
\(0.705a\le b\le0.71a\), whence \(0.70\le q\le0.72\) by
\(q(a+q)=b\).

\subsection{Density and positivity}
For each radius \(h=0.02,0.04,0.10\) use the probability density
obtained by normalizing
\[
 b_h(x)=\exp\big(-h/(h+x)-h/(h-x)\big)\quad (|x|<h),
 \qquad b_h(x)=0\quad(|x|\ge h).
\]
Use these respectively in the lift \(\chi\), in \(v_*\) and for the
interpolation function \(\varphi\).
On \(|z-x|\le x/2,\ x>0\), we have
\(\operatorname{Re}(1/z)\ge1/(2x)\). Thus the \(\ell\)-th derivative
of \(\exp(-h/x)\) on the positive half-line has modulus at most
\[
 \ell!(2/x)^\ell e^{-h/(2x)}
          \le (4/h)^\ell(\ell!)^2 .
\]
At scale \(2^{10}\) each normalized density has norm at most \(2^{12}\),
since \((1-200/1024)^{-2}<2\) and the integral on
\([-h/2,h/2]\) is at least \(he^{-8/3}>2^{-11}\).
Convolution with a probability measure preserves this upper bound.

In Lemma~\ref{lem:transition}, \(\psi\ge e^{-9}>2^{-14}\)
on \([0.03,0.035]\) since the normalizing integral is at most one.
At \(W'=B+0.02\) the simplex formula gives
\[
 v_*(W')\ge (1/200)\,2^{-14}\,(0.01)^2/10>2^{-40}.
\]
On the two ranges affected by the perturbation,
\(\mathcal L v_*\) is at least \(2^{-42}\). Indeed the positive
side uses \(1-q\ge0.28\). On the negative side the \(j=0\) summand
is at least \(qv_*(W')\) when the subtraction vanishes and at least
\((q-0.54^2)/(2ds)\) otherwise.
At most sixteen terms of \(\mathcal L\) are needed on \([-W',W']\),
as follows from \(W<3,\ d\ge1.7,\ s>2\).
Consequently a permissible perturbation of sup norm at most \(2^{-52}\)
leaves \(v\ge2^{-41}\) on this interval and \(v p_u\ge2^{-43}\)
on \([-2,2]\).

For \(v_*\) start at scale \(2^{10}\) and for \(v\) we will have
\(\norm v{2^{89}}\le2^{13}\). The latter bound also gives
\(p_u\ge2^{-56}\) on \([-2,2]\), enough for the chosen \(\kappa\).
For the two densities take the larger scales \(S=2^{80},2^{150}\),
respectively. In each case the positive-order part of the density
norm decreases to at most \(2^{-42}\), so the reciprocal on
\([-W',W']\) costs at most \(2^{42}\). Thus \(\norm{p_u}S\le2^{62}\)
by the sixteen-term bound and the constant extension. For each
two-digit word \(w\) we get
\(\norm{F_{v,w}}S\le2^{137}\), and likewise for \(v_*\) at its
respective scale.

\subsection{The two differences and the initial error}
In \eqref{eq:translation} the constant can be taken as \(3H\)
because \(\sup_{\ell\ge0}2^{-\ell}(\ell+1)^2\le3\).
At most ten translates are needed in each periodization of a
displaced word density over \([0,1]\). Thus
\[
 \norm{\mathcal E(v_*)}{2^{81}}
 \le4\cdot10\cdot3\cdot2^{80+137}r\le2^{224}r .
\]
For either multiplier in Lemma~\ref{lem:inverse} we claim
\[
 \min(\operatorname{dist}(kq,\Z),\operatorname{dist}(k/q,\Z))
     \ge 2^{-10}k^{-3}\qquad(k\ge1).
\]
Indeed \(|q-1/\sqrt2|\le2/a\) and \(|1/q-\sqrt2|\le5/a\) follow
from \(q=b/(a+q)\) and \(a^2-2b^2=1\).
The two limiting numbers times \(k\) have distance at least \(1/(4k)\)
from the integers by taking differences of squares.
If \(k^2\le a/128\), subtract \(5k/a\). Otherwise
\(\alpha\le256k^2\), and the two algebraic norm inequalities of
Lemma~\ref{lem:inverse} apply with \(|m|\le2k\).
The reciprocal of the product multiplier is therefore at most
\(2^{20}|k|^6\). Since \(\sum_{k\ne0}|k|^{-2}<4\),
\[
 \|G^{(\ell)}\|_\infty\le 2^{22}\|g^{(\ell+8)}\|_\infty .
\]
Eight differentiations cost at most
\(\prod_{t=0}^7(3\cdot2^{81+t})\le2^{692}\) at scale \(2^{89}\).
The lift costs \(2^{12}\) and the two differences together cost four.
This proves
\begin{equation}\label{eq:numcorrection}
 \norm{v-v_*}{2^{89}}\le 2^{224+22+692+12+2}r=2^{952}r.
\end{equation}
In particular the two assumptions on the perturbed density used
above hold.

At \(S=2^{150}\), subtracting the quotients for \(p_1\) and using
\(p_0=1-p_1\) gives
\[
 \norm{p_u(v)-p_u(v_*)}S\le
  2^{42}(16+2^{62})\norm{v-v_*}S
  \le2^{106}\norm{v-v_*}S.
\]
Subtracting the two-digit products now costs at most
\(2^{124}+2\cdot2^{13+62+106}\le2^{183}\) times the density
difference. Hence
\(\norm{\mathcal E(v)-\mathcal E(v_*)}{2S}
 \le120\cdot2^{150+183+952}r^2\le2^{1292}r^2\).
For each displacement of size at most \(r^\ell\), \(\ell\ge2\),
including the final displacement, the cost at scale \(2S\) is at most
\[
 30\cdot2^{150+13+63(\ell+1)} r^\ell .
\]
This uses at most \(2^{\ell+1}\) words. The geometric sum is below
\(2^{370}r^2\), so the full periodized density differs from one by
at most \(2^{1300}r^2\) in norm.

Take \(\rho=63/64\) in \eqref{eq:gevrey}. Its prefactor for \(D=1\)
is less than \(2^6\) and the exponential rate at scale \(2S\) is
at least \(2^{-76}\). For \(j\ge1\) the conditional phase estimate
in Proposition~\ref{prop:seed} costs at most
\(1+2\pi m_i\sum_{\ell\ge1}2^{63\ell}r^{\ell-1}\)
before multiplication by \(v\).
Thus the line estimate has prefactor at most \(2^{90}(1+m_i)\)
including the length of the support. Use
\(m_i^3\exp(-2^{-77}\sqrt{m_i})\le 6!\,2^{462}\)
and \(m_i^{-2}\le r^2\) for these levels. Combining the two cases
gives the uniform estimate
\begin{equation}\label{eq:numseed}
 \|\Phi_L^0\|_W\le2^{1310}r^2\le R/8.
\end{equation}

\subsection{Interpolation, positivity and remainder}
The scale \(H\) accommodates the norms just estimated.
For \(\ell=\log(2+m_i)\), \(A\ge6800\), we have
\[
 5\log m_i+4\ell^2/A\le
 \begin{cases}
  3672 & \ell\le680,\\
  \ell^2/100 & \ell>680 .
 \end{cases}
\]
In the latter case \(\ell/680\le\exp((\ell-680)/8)\).
Since \(e^{170}\ge2^{238}\), we obtain
\[
 \ell^2/100\le 2^{-223}e^{\ell/4}
 \le 2^{-222}m_i^{1/4}\le\sqrt{s_i}/4 .
\]
Here and below the elementary bounds \(e^2<8,\ e^5>128\)
follow from \(8/3<e<11/4\).
Since \(C_5\le2^{13}\) and \(e^{3672}<2^{5508}\),
\eqref{eq:cost} holds with \(U=2^{5560}\).
Also
\[
 m_i\sqrt r\,e^{-s_i/2}\le2(256/\tau)^2\sqrt r\le1/4.
\]

The chord in \eqref{eq:chord} is at least \(1/(2m_i)\).
For \(j=0,\ |k|\le b/4\) use
\(1/(4|k|)-|k|/b^2\ge1/(8|k|)\) for the distance to an integer,
and otherwise use \(4/b\) for the chord. The last chord in
\eqref{eq:diagonal} is at least \(3|\mu_i|r^{n_i}\).
Therefore \(|D_{i,n_i}|^{-1}\le m_i^2\alpha^{n_i}\).
As \(\sup_{s\ge0}\exp(\sqrt{s}/4-2s)<3\), the left side of
\eqref{eq:small} is at most
\(24 C_0 U\beta\le24\cdot2^{61+5560-5800}\le\kappa\delta/2\).

Each block at scale \(H_T\) now costs at most \(2^{62}\) in norm,
using \(2^{42}\) for the local reciprocal of \(v\).
Summing over all partitions and words in the tail estimate gives
\[
 \norm{B_D(\cdot;\nu)-1}{H_T}
 \le2\pi|\nu|\sum_{\ell\ge1}2^{64\ell}r^{\ell-1}
 \le 2^{68}|\nu|.
\]
The relative error in \eqref{eq:diagonal} is at most \(2^{69}r\).
The constant in \eqref{eq:vbound} is at most \(2^{70}\).
For \eqref{eq:center} it is at most
\(2^{69}(H+1)\le2^{940}\).
For \(p\ge1\) the prefix weight has norm at most
\(2^{55+63p}\), using \(q^{-p}\le2^p\).

In the final summation after \eqref{eq:raw} we use
\[
 (m_i+\Delta)\exp(-\tau\sqrt\Delta/32)
 \le m_i\big(1+2(32/\tau)^2\big)\le 2^{876}m_i
\]
and \(q^{-1}<2\). Accounting for the two first bits, the \(2^p\)
prefixes, the Fourier constant \(2^6\) and the sum in \eqref{eq:cost},
the weighted error divided by \(R\) is bounded by
\begin{align*}
 2^{69}r+
 2^{1+6+3+877} U r^{-1/16}
 \left(2^{940} r+2^{125}\sum_{p\ge1}(2^{64}r)^p\right)
 \le 2^{7400}r^{15/16}\le 1/8 .
\end{align*}
For the first inequality we used
\(\sum_{p\ge1}(2^{64}r)^p\le 2^{65}r\). After division by \(r^{15/16}\)
the coefficient is at most
\(2^{69}+2^{6447}(2^{940}+2^{190})<2^{7388}\).
Together with \eqref{eq:numseed} this supplies both inequalities in
Lemma~\ref{lem:mix} for every base under consideration.

Finally write \(a_j+b_j\sqrt2=(3+2\sqrt2)^{2^j}\).
Squaring gives \(a_{j+1}=2a_j^2-1\), hence
\(2a_{j+1}-1\ge(2a_j-1)^2\). From \(a_1=17\) we obtain
\(2a_{12}-1\ge2^{5\cdot 2^{11}}\), so \(a_{12}\ge2^{10239}\).
As \(2^{12}=4096\), this proves the last assertion of
Proposition~\ref{prop:explicit}.
\section{Formal verification and materials}\label{sec:formal}
The Goldbach platform accepted a Lean~4 refutation of the
\href{https://github.com/google-deepmind/formal-conjectures/blob/3bc39c3ca064f803f3c959ece04039846e6b3b33/FormalConjectures/Books/BugeaudDistributionModuloOne/Problem10_61.lean}{formal statement of Problem~10.61}
on 27 December 2026. The
\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/commit/54162174da76d7c8eb5545c8cae47d3e819a8598}{verification record}
concerns the negation of the universal assertion, with positive
exponents and closed intervals. The proof uses the existence of a
base with the requisite finite laws. Its dependencies also establish
the existence of arbitrarily large such bases.
The \href{https://github.com/ltlittlekk/goldbach-book-10-61-evidence/tree/2e2f71b229980e3a561afce926bfb8ff20dd172d}{reproduction archive}
contains the accepted sources, a shorter account of the qualitative
argument, digests and build instructions. The local replay used
Lean~4.36.0 and
\href{https://github.com/leanprover-community/mathlib4/tree/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{mathlib at revision \texttt{fc4f59e577fe}}.
The formal Weyl criterion uses adaptations from
\href{https://github.com/rwst/Pisot-Cantor-61/tree/a464f1cd3c8d14229a2f1d7881773987446d0df0}{Stephan's CC0 development}.

\paragraph{Scope of the extension.}
The assertion for every sufficiently large member of the family
and the explicit bound in Proposition~\ref{prop:explicit} were
checked separately in local Lean developments. These extensions lie
outside the cited verification record and archive.
For a base satisfying \(a\ge100\), \(b>1\), the Pell equation,
\(\alpha=a+q\), \(\alpha q=b\) and \(0.70\le q\le0.72\), the
quantitative development proves that \(\alpha\ge2^{10200}\)
suffices for the finite laws. It also checks the closed-interval
conclusion for the base with exponent \(4096\).

\paragraph{Comparison of proofs.}
The formal construction uses finite averages of translates based
on Pell approximants in place of the periodic Fourier inverse
in Lemma~\ref{lem:inverse}. It bounds finite sums of derivatives
pointwise and uses a quadratic estimate for the product over distant
levels in Lemma~\ref{lem:interpolate}. It suffices to treat the four
phase choices per coordinate of Lemma~\ref{lem:mix}. The consistent
laws need only exist up to each prescribed observation length and
may depend on that length.
The smooth functions also differ. In the exponent defining \(b_h\)
in Appendix~\ref{sec:explicit}, the formal construction uses
numerators \(1\) in place of \(h\). The two sets of intermediate
constants are specific to the respective arguments.
The formal checks apply to the stated conclusions and do not
certify each step of the written argument.

\paragraph{Use of AI.}
OpenAI Codex was used extensively in the research and preparation
of this article. Its contributions included proposing the construction,
deriving estimates, writing Lean and Python code, comparing sources,
drafting and revising the text, and typesetting the diagram.
Separate Codex sessions reviewed parts of the argument.
The Goldbach record identifies the model used for the formal
submission as \texttt{gpt-6.3-astra}. The mathematical inputs included
the problem statement, project notes and the sources cited here.

\end{document}